\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=150mm,textheight=231mm,centering]{geometry}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Denominator exponents for rational Collatz cycles with repeated blocks},
 pdfauthor={MoZiling8},pdfsubject={Research preprint, version 1.0.0},pdflang={en}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\bmY}{\mathbf y}
\newcommand{\bZ}{\mathbf z}
\newcommand{\eps}{\varepsilon}
\newcommand{\B}{B_S}
\allowdisplaybreaks[1]
\title[Denominator exponents for rational Collatz cycles]{Denominator exponents for rational Collatz\\ cycles with repeated blocks}
\author{\NoCaseChange{MoZiling8}}
\date{December 27, 2026 (UTC). Preprint, version 1.0.0}
\begin{document}
\begin{abstract}
A primitive parity word of length $L$ and weight $p$ determines a rational
Collatz cycle with reduced denominator $d$. We study the exponent
$\log d/\log\max(2^L,3^p)$ for words formed from a fixed number $r$ of
powers separated by arbitrary connectors. The total length of the bases
and connectors is required to be $o(L)$. Every subsequential limit of the exponent is
rational and at least $1/r$. Its reduced denominator eventually divides
both $L$ and $p$ along the convergent subsequence. For two powers the
set of possible limits is exactly $1$ and $1-1/q$ for integers $q\ge2$.
All occur on positive rational cycles. We reduce cancellation to a
polynomial common factor using the moving gcd theorem of Grieve and Wang.
A count of roots yields the lower bound and an equality criterion.
\end{abstract}
\maketitle

\section{The denominator problem}

For rational numbers with odd denominator, parity is the parity of the
reduced numerator. The shortcut Collatz map acts by $T_0(x)=x/2$
on even inputs and $T_1(x)=(3x+1)/2$ on odd inputs. For a word
$W=w_0\cdots w_{L-1}$ we write $T_W=T_{w_{L-1}}\circ\cdots\circ T_{w_0}$
for the formal composition, defined on all rationals. Write $p=|W|_1$
for its weight. Then
\begin{equation}\label{eq:affine}
 T_W(x)=\frac{3^p x+C_W}{2^L},\qquad
 C_W=\sum_{i:w_i=1} 2^i3^{\sum_{j>i}w_j}.
\end{equation}
The unique fixed point is $x_W=C_W/D$, where $D=2^L-3^p\ne0$.
It realizes the prescribed word. Indeed, $x_W$ has odd denominator,
and reducing $2^L x_W=3^p x_W+C_W$ modulo $2$ gives the first bit.
The first image is the fixed point for the rotated word, so the same
argument applies at every step. Each reduced denominator divides its predecessor,
so the denominators are constant around the cycle. For background
on rational cycles see Lagarias~\cite{Lagarias}.

A word is \emph{primitive} if it is not a proper power. Its length is
then the least period. We set
\begin{equation}\label{eq:alpha}
 d(W)=\frac{|D|}{\gcd(|D|,C_W)},\qquad
 H=\max(2^L,3^p),\qquad
 \alpha(W)=\frac{\log d(W)}{\log H}.
\end{equation}
All logarithms are natural unless the base is indicated.
For $p>0$ the sign of the cycle is the sign of $D$. We allow both signs.

\subsection*{Main results}
Throughout, $r\ge1$ is fixed. Consider sequences of primitive words with
$L\to\infty$ which, after a possible rotation, have the form
\begin{equation}\label{eq:blocks}
 W=P_1^{n_1}E_1\cdots P_r^{n_r}E_r,\qquad
 \sum_{i=1}^r (|P_i|+|E_i|)=o(L).
\end{equation}
Each $P_i$ is nonempty, $n_i$ is a positive integer, and $E_i$ may be
empty. All these data may vary with the word.

\begin{theorem}\label{th:main}
Under \eqref{eq:blocks}, every subsequential limit of $\alpha(W)$ is
a rational number in $[1/r,1]$. If the limit on a subsequence is $a/b$
in lowest terms, then $b\mid L$ and $b\mid p$ for all sufficiently late
terms of that subsequence. In particular, $\gcd(L,p)=1$ throughout a
sequence implies $\alpha(W)\to1$.
\end{theorem}

\begin{theorem}\label{th:two}
For $r=2$, the set of limits over all sequences satisfying
\eqref{eq:blocks} is
\[
 \{1\}\ \cup\ \{1-1/q:q\in\Z,\ q\ge2\}.
\]
Every listed value occurs on a sequence of positive rational cycles.
\end{theorem}

For example, $3/5$ exceeds the lower bound for two powers, yet it is
excluded as a limit. Individual finite words need not have exponents
in the displayed set. Theorem~\ref{th:main} rules out a sequence of
integer cycles satisfying \eqref{eq:blocks}. The argument gives no
effective length threshold. It places no restriction on cycles outside
the stated class or on nonperiodic divergent trajectories.

\subsection*{Related results}
The periodic-dictionary estimate in \cite[Corollary 7]{Dictionary}
gives effective denominator growth in terms of the odd period and
the cost of describing a positive cycle using a fixed dictionary of
division exponents. Shift mismatch counts on the shortcut clock yield
another family of lower bounds~\cite{Shift}. For rotations produced by
two disjoint, oppositely oriented swaps, \cite[Theorem 2a]{Swaps}
derives proportional exponent pairs and a lower bound involving
$|A^m-B^m|/|A-B|$. The same type of quotient appears in our examples.
No swap hypothesis is imposed in \eqref{eq:blocks}. Statistical
questions include the cancellation law for random parity words
\cite{Hong} and the distribution of denominators at a given
ordinary period \cite{Ordinary}.
Here the bases in \eqref{eq:blocks} may grow and the connectors need
not lie in a fixed dictionary. Our question concerns the individual
limit values after normalization by $\log H$. We use a moving
polynomial gcd estimate~\cite{GW} to isolate the cancellation that
survives at this scale. Each join contributes at most one term. Common roots
of a binomial and the resulting sparse polynomial account for the
entire limiting loss. In the normalized two-term case, a nonconstant common factor
has degree one.

\section{Arithmetic preliminaries}

For $z\in\Q$ write $h(z)=\log\max(|a|,b)$ if $z=a/b$ in lowest
terms with $b>0$. In particular $h(0)=0$. Put $S=\{\infty,2,3\}$.
Write $v_\ell$ for the valuation with $v_\ell(\ell)=1$. For nonzero
rationals define
\[
 A_S(z)=\sum_{\ell\ne2,3}v_\ell(z)\log\ell,\qquad
 \B(z,w)=\sum_{\ell\ne2,3}\min(v_\ell(z),v_\ell(w))\log\ell,
\]
where the sums are over primes. Both quantities are signed. We have
$A_S(z)\le h(z)$. Multiplication of either argument of $\B$ by an
$S$-unit leaves it unchanged. For $w-cz\ne0$ one has
\begin{equation}\label{eq:translation}
 |\B(z,w-cz)-\B(z,w)|\le h(c).
\end{equation}
Indeed the local minimum can decrease by at most the exponent of
$\ell$ in the denominator of $c$. Adding $cz$ back gives the reverse
bound. Multiplication of $w$ by a nonzero $c$ changes $\B$ by at most
$2h(c)$, by summing the absolute valuations of $c$.

\begin{lemma}\label{lem:sep}
As $L\to\infty$ with $1\le p\le L$,
$\log|2^L-3^p|=\log H+o(L)$.
\end{lemma}
\begin{proof}
Otherwise $|2^L-3^p|\le H^{1-\eps}$ infinitely often for some
$\eps>0$, with $3^p/H\to1$ there. Apply the Subspace Theorem
in the form of \cite[(1.1)]{EF} to $(2^L,3^p)$. At infinity take
the forms $X_1,X_1-X_2$, and at $2,3$ take $X_1,X_2$. The product
of the six absolute values is $|2^L-3^p|/3^p<H^{-\eps/2}$ eventually.
The vector is primitive, and normalization divides this product by
$H^2$. Thus a finite union of rational lines contains the vectors,
which is impossible since distinct pairs $(L,p)$ give distinct ratios.
\end{proof}

\begin{lemma}[Moving gcd estimate]\label{lem:gw}
Let $\bmY=(y_1,\ldots,y_k)$ be a sequence of rational $S$-unit points
with $\max_i h(y_i)\asymp L$ and
\begin{equation}\label{eq:indep}
 h(\bmY^{\mathbf a})\asymp_{\mathbf a} L
 \quad\text{for every fixed }\mathbf a\in\Z^k\setminus\{0\}.
\end{equation}
Let $F_1,F_2\in\Q[\bZ]$ vary with the point, with bounded degrees,
coefficient heights $o(L)$, and nonzero evaluations. If they are
coprime for each point, then $\B(F_1(\bmY),F_2(\bmY))=o(L)$.
\end{lemma}
\begin{proof}
At primes outside $S$, negative contributions in absolute sum are
$o(L)$ by clearing coefficient denominators. If either polynomial
is constant, the sum of positive contributions is at most its height.
Otherwise suppose the positive sum is at least $\delta L$ infinitely
often, and pass to such a subsequence of fixed positive degrees.
The projective coefficient heights are $o(L)$, so the slow growth
condition of Grieve and Wang~\cite[Theorem 3.1]{GW} holds.
Their first alternative bounds the positive sum on an infinite
subset by $\eps\max_i h(y_i)$, impossible for sufficiently small
fixed $\eps$. In the second alternative, after passing to a further
subsequence the points belong to translates of a fixed proper
algebraic subgroup of the torus by points of height $o(L)$.
A nontrivial character trivial on that subgroup would have height
$o(L)$ on the sequence, contrary to \eqref{eq:indep}. For completeness, choose a nonzero Laurent polynomial with a minimal
number of terms vanishing on the subgroup. It has at least two
terms. Translate by a subgroup element and subtract a scalar multiple
of the original to cancel one term. Minimality forces every term to
cancel, so the ratio of any two of its distinct monomials restricts to
the trivial character.
\end{proof}

\section{From block boundaries to a common factor}

Fix a subsequence on which $\alpha(W)$ converges. In proving
necessary conditions we may always take further subsequences.
First arrange that the length fractions of all the powers converge.
Absorb powers of vanishing relative length into the neighboring
connectors, rotating if needed. This leaves $h_0$ powers, where
$1\le h_0\le r$, with lengths at least $\eta L$ for some fixed
$\eta>0$. The enlarged connectors still have total length $o(L)$.
Relabel the surviving pieces $U_i=P_i^{n_i}E_i$ in cyclic order.

\subsection*{One contribution per join}
Put $s_i=x_{P_i}$, $s_{h_0+1}=s_1$, $e_i=T_{E_i}(s_i)$ and
$c_i=e_i-s_{i+1}$. For an empty connector use the identity map.
All $s_i,e_i,c_i$ have height $o(L)$ by \eqref{eq:affine}. In fact
the constants and multipliers of a word of length $l$ have logarithmic
size $O(l+1)$. Write $(t_i,k_i)$ for the length and weight through
$U_i$, and put
\[
 Y_i=2^{t_i}3^{-k_i},\qquad Y_0=1,\qquad
 X=Y_{h_0}=2^L3^{-p}.
\]
Since $T_{U_i}(s_i)=e_i$ and its slope is $Y_{i-1}/Y_i$, composition gives
\begin{equation}\label{eq:join}
 \frac{C_W}{3^p}=\sum_{i=1}^{h_0}(Y_i e_i-Y_{i-1}s_i)
       =s_1(X-1)+G,\qquad G=\sum_{i=1}^{h_0}c_iY_i .
\end{equation}
If $G=0$, then $x_W=s_1$. The unique infinite parity record of
this point would have period $|P_1|<L$ for large $L$, contrary to
primitivity. Hence at least one $c_i$ is nonzero.

After extraction let $i_0<\cdots<i_{m-1}$ be the fixed indices of
the nonzero coefficients. Define
\[
 Z_j=c_{i_j}Y_{i_j},\qquad G_0=G/Y_{i_0}=
 \sum_{j=0}^{m-1} c_{i_j}2^{l_j}3^{-b_j},\qquad
 (l_j,b_j)=(t_{i_j}-t_{i_0},k_{i_j}-k_{i_0}).
\]
Thus $(l_0,b_0)=(0,0)$. Primitivity gives $p\ge1$ for $L>1$, so
$\gcd(D,6)=1$. By \eqref{eq:translation} and \eqref{eq:join},
\begin{equation}\label{eq:arith}
 \log\gcd(|D|,C_W)=\B(X-1,G_0)+o(L).
\end{equation}

\subsection*{The group of limiting positions}
Pass to a subsequence on which the following limits exist:
\[
 v_*=\lim (L,p)/L,\qquad v_j=\lim (l_j,b_j)/L\quad(0\le j<m).
\]
The first coordinates of the $v_j$ are strictly increasing in
$[0,1)$, with $v_0=0$. This uses the positive lengths of the
surviving powers, including the arc around the cut. The subgroup
$\Gamma\subset\mathbb R^2$ generated over $\Z$ by $v_*,v_0,\ldots,v_{m-1}$
is free abelian of finite rank $k$. Its rank may exceed two.
The Euclidean algorithm on the coordinates of $v_*$ in any integral
basis gives a basis $\gamma_1,\ldots,\gamma_k$ for which
\[
 v_*=g\gamma_1,\qquad
 v_j=\sum_{a=1}^k m_{ja}\gamma_a,\qquad g\ge1.
\]
The vectors $\mathbf m_j=(m_{j1},\ldots,m_{jk})$ are distinct,
and $\mathbf m_0=0$.

Express each $\gamma_a$ as a fixed integral combination of the
generators. Apply that combination to the actual pairs $(L,p)$ and
$(l_j,b_j)$, obtaining $(A_a,B_a)$ with
$(A_a,B_a)/L\to\gamma_a$. Set $y_a=2^{A_a}3^{-B_a}$.
Every nonzero fixed integral combination of the $\gamma_a$ has a
nonzero coordinate. Thus at least one of the valuations at $2,3$
of the associated monomial grows linearly in absolute value. This
proves \eqref{eq:indep}. Also
\begin{equation}\label{eq:basicH}
 h(y_1)=g^{-1}\log H+o(L)
\end{equation}
since $y_1^g$ differs from $X$ by a factor of height $o(L)$.

With indeterminates $\bZ=(z_1,\ldots,z_k)$, write $z=z_1$.
The preceding choices give exact evaluations
\begin{align}
 f(z)&=\beta z^g-1, & f(y_1)&=X-1,\label{eq:f}\\
 P(\bZ)&=\sum_{j=0}^{m-1}d_j\bZ^{\mathbf m_j},
      & P(\bmY)&=G_0.\label{eq:P}
\end{align}
Here $\beta=X/y_1^g$ and $d_j=c_{i_j}2^{l_j}3^{-b_j}/\bmY^{\mathbf m_j}$
are nonzero and of height $o(L)$, because the discrepancies in
each exponent pair are $o(L)$. Multiply the Laurent polynomial $P$
by a fixed monomial to clear negative powers, obtaining $P^+$.
This preserves the signed gcd in \eqref{eq:arith}.

\begin{proposition}\label{prop:factor}
Let $J$ be the monic gcd of $f$ and $P^+$ over $\Q[\bZ]$.
It belongs to $\Q[z]$. After passing to a subsequence where
$j_*=\deg J$ is constant, one has
\begin{equation}\label{eq:factor}
 \alpha(W)=1-\frac{j_*}{g}+o(1).
\end{equation}
The denominator of $j_*/g$ in lowest terms divides both $L$ and $p$.
\end{proposition}

\begin{proof}
All divisors of $f$ are univariate, up to a scalar. The factors
$J,f/J$ have coefficient heights $o(L)$. Indeed, clearing the
denominators of $f$ gives a primitive integer binomial with coefficients
of size $\exp(o(L))$. By Gauss's lemma any primitive integer factor has
leading coefficient bounded by that of the binomial in absolute value.
The roots have absolute value $\beta^{-1/g}=\exp(o(L))$,
so the elementary symmetric functions give the same size bound for
the remaining coefficients. Dividing $P^+$ by the monic $J$ in
$z$ takes a bounded number of rational operations on coefficients,
hence $P^+/J$ has coefficient heights $o(L)$ as well.

The evaluations of $f$ and $P^+$ are nonzero. Applying
Lemma~\ref{lem:gw} to the coprime quotients and taking the common
factor out of the local minima gives
\begin{equation}\label{eq:gcdfactored}
 \B(X-1,G_0)=A_S(J(y_1))+o(L).
\end{equation}
For either $K=J$ or $K=f/J$ we have
\[
 A_S(K(y_1))\le h(K(y_1))\le (\deg K)h(y_1)+o(L).
\]
For the last bound, clear coefficient denominators and homogenize
at the reduced numerator and denominator of $y_1$. The two left
sides add to $A_S(X-1)=\log|D|$, which by Lemma~\ref{lem:sep}
and \eqref{eq:basicH} equals $g h(y_1)+o(L)$.
Thus each bound is attained up to $o(L)$. Equations
\eqref{eq:arith} and \eqref{eq:gcdfactored} now give \eqref{eq:factor}.

Let $R$ be the product of the roots of $J$, with empty product $1$.
It is rational and $R^g=\beta^{-j_*}$. Since
$\beta=2^{L-gA_1}3^{-(p-gB_1)}$, the valuations at $2$ and $3$
give $g\mid j_*L$ and $g\mid j_*p$. This proves the divisibility
assertion.
\end{proof}

\section{Counting roots and characterizing equality}

\begin{lemma}\label{lem:roots}
In Proposition~\ref{prop:factor} one has $(g-j_*)m\ge g$.
If equality holds, then $k=1$, $g=m$ and $j_*=g-1$.
\end{lemma}

\begin{proof}
Group the terms of $P^+$ by the exponents of all variables other
than $z$. The common factor $J$ divides each resulting coefficient
polynomial in $z$. In a group of size $s$ the exponents $e_1,\ldots,e_s$
of $z$ are distinct modulo $g$. Indeed, a congruence within a
group would make the two corresponding $v_j$ differ by an integer
multiple of $v_*$. Their first coordinates are distinct and differ
by less than one.

Choose $\lambda^g=\beta^{-1}$ and a primitive $g$th root of unity
$\zeta$. The coefficient polynomial of this group takes values
\[
 F(t)=\sum_{\nu=1}^s a_\nu\lambda^{e_\nu}(\zeta^{e_\nu})^t
 \quad(t\in\Z/g\Z)
\]
at the roots $\lambda\zeta^t$ of $f$, with each $a_\nu\ne0$.
It cannot vanish at $s$ cyclically consecutive indices, since the
corresponding Vandermonde matrix is invertible. Counting all $g$
windows of length $s$, each nonzero value is counted $s$ times.
All $j_*$ roots of $J$ are zeros of $F$. Consequently
$g\le s(g-j_*)\le m(g-j_*)$. This also follows from the finite
Fourier uncertainty principle~\cite{MOP}.

In the equality case $s=m$, so there is only one group. Since
$\mathbf m_0=0$, all the $v_j$ are multiples of $\gamma_1$ and
$k=1$. Now $0\le m_{j1}<g$ and one exponent is $0$, so we take
$P^+=P$. Every window of length $m$ contains exactly one nonzero
value. In particular $m\mid g$ and all the nonzero indices are
congruent to a fixed $t_0$ modulo $m$. Write
$F(t)=\sum_{e=0}^{g-1}u_e\zeta^{et}$. Fourier inversion gives
$u_{e+g/m}=\zeta^{-t_0g/m}u_e$, with subscripts modulo $g$.
Thus the support, of size $m$ and containing $0$, consists of the
multiples of $g/m$. Since $g$ and the support exponents generate
$\Z$ in the basis of $\Gamma$, we must have $g/m=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Proposition~\ref{prop:factor} and Lemma~\ref{lem:roots} give
$1-j_*/g\ge1/m\ge1/r$ on the extracted subsequence. This is the
limit on the original convergent subsequence. If the divisibility
assertion failed infinitely often there, repeating the extraction
on those terms would give the very same reduced denominator and
a contradiction. Finally, $0\le\alpha(W)\le1$, so if $\gcd(L,p)=1$
the only possible limit point is $1$.
\end{proof}

The next result records what equality entails for actual joins. Use
the original decomposition \eqref{eq:blocks}, before any absorption.
Form $Y_i,c_i$ as in \eqref{eq:join} and write $Z_j=c_{j+1}Y_{j+1}$
for $0\le j<r$, including any zeros.

\begin{proposition}\label{prop:eq}
For $r\ge2$, $\alpha(W)\to1/r$ if and only if, eventually,
all $Z_j$ are nonzero and there is a rational $T$ depending on
the word such that
\begin{equation}\label{eq:geometric}
 T^r=X,\qquad Z_j=Z_0 T^j\quad(0\le j<r).
\end{equation}
In this case the length of every $U_i$ is $L/r+o(L)$ and its weight
is $p/r+o(L)$.
\end{proposition}
\begin{proof}
If the limit is $1/r$, then on every extraction above
$m=h_0=r$. No powers have been absorbed and no zero joins omitted.
Lemma~\ref{lem:roots} gives $k=1$, $g=r$, and $P$ has all exponents
$0,\ldots,r-1$ in order. The one root $\rho$ of $f$ missing from
$J$ is rational since $f/J$ is linear. As $J$ divides $P$ and
both have degree $r-1$,
\[
 \frac{P(z)}{P(0)}=\frac{f(z)}{f(0)}\,\frac{-\rho}{z-\rho}
     =\sum_{j=0}^{r-1}(z/\rho)^j .
\]
Termwise evaluation gives \eqref{eq:geometric} with $T=y_1/\rho$.
A subsequence violating this condition infinitely often would yield
the same derivation on its own terms. Cyclically shifting the list
of pieces preserves \eqref{eq:geometric}, since the prefix factors
that pass through the cut acquire a factor $X=T^r$.

Conversely, \eqref{eq:geometric} gives
$G=Z_0(X-1)/(T-1)$ and $T=\sigma 2^{L/r}3^{-p/r}$, with
$\sigma=\pm1$, $\sigma^r=1$, and $r\mid L,p$.
Outside $S$, the quotient $(X-1)/(T-1)$ is integral and divides
$X-1$ there. The factor $Z_0$ is an $S$-unit times a nonzero
coefficient of height $o(L)$. Applying \eqref{eq:translation}
to \eqref{eq:join} yields
\[
 \log d(W)=A_S(T-1)+o(L)
   =\log|\sigma 2^{L/r}-3^{p/r}|+o(L)
   =r^{-1}\log H+o(L).
\]
Use Lemma~\ref{lem:sep} for the difference and the elementary
bound for the sum. Taking the valuations at $2,3$ in successive
ratios $Z_{j+1}/Z_j=T$ gives the length and weight assertions,
since $h(c_i)=o(L)$ and the remaining piece follows by subtraction.
\end{proof}

\section{Two powers}

\subsection*{The only possible losses}
With $r=2$ use $Z_0=c_1Y_1$ and $Z_1=c_2X$ for the two
contributions in \eqref{eq:join}.

\begin{proposition}\label{prop:two}
If $\alpha(W)$ has a limit less than $1$, the limit is $1-1/q$
for a fixed integer $q\ge2$. Moreover $Z_0 Z_1\ne0$ eventually,
and for each sufficiently late word some integer $u$ satisfies
\begin{equation}\label{eq:power}
  0<u<q,\qquad \gcd(u,q)=1,\qquad
  (-Z_1/Z_0)^q=X^u .
\end{equation}
Conversely, for fixed $q$ this eventual condition implies that limit.
\end{proposition}

\begin{proof}
On the extraction of Proposition~\ref{prop:factor}, one needs
$j_*>0$. Thus $m=2$ and no power can have been absorbed. If the
two terms of $P$ are in distinct groups in Lemma~\ref{lem:roots},
a monomial coefficient forces $j_*=0$. Hence $k=1$ and
\[
 f(z)=\beta z^g-1,\qquad P(z)=d_0+d_1z^u,\qquad
 0<u<g,\qquad \gcd(u,g)=1.
\]
The last assertion holds because the two nonzero limiting vectors
generate $\Gamma$. Two common roots would have a ratio whose
$g$th and $u$th powers both equal $1$. Thus $j_*=1$, and the
limit is $1-1/g$. A common root $\rho$ satisfies
$\rho^g=1/\beta$, $\rho^u=-d_0/d_1$, giving
$-Z_1/Z_0=(y_1/\rho)^u$ and \eqref{eq:power} with $q=g$.
The limit determines $q$ uniquely. As in Theorem~\ref{th:main},
apply the argument to any putative infinite subsequence of exceptions.

Conversely put $V=-Z_1/Z_0$. By B\'ezout's identity there is
$T\in\Q^\times$ with $T^q=X$ and $T^u=V$. Indeed, take
$T=X^a V^b$ where $aq+bu=1$. Now $G=Z_0(1-T^u)$.
Since $T$ is an $S$-unit, for every $\ell\ne2,3$ and $e\ge1$
the congruences $T^q\equiv T^u\equiv1\pmod{\ell^e}$ hold precisely
when $T\equiv1\pmod{\ell^e}$. By \eqref{eq:join} and
\eqref{eq:translation},
\[
 \log\gcd(|D|,C_W)=\B(T^q-1,T^u-1)+o(L)
               =A_S(T-1)+o(L)=q^{-1}\log H+o(L).
\]
The last estimate includes the possibility of negative $T$ as in
Proposition~\ref{prop:eq}. This proves the converse.
\end{proof}

\subsection*{A direct check of necessity in Proposition~\ref{prop:two}}
One can also obtain \eqref{eq:power} without constructing $\Gamma$.
This argument still uses the moving gcd theorem. Suppose the limiting
exponent is less than $1$. By Lemma~\ref{lem:sep} the logarithm of
the cancelled gcd is at least $\delta L$ for some $\delta>0$.
A single surviving contribution in \eqref{eq:arith} has signed gcd
at most $o(L)$, since it is a small coefficient times an $S$-unit.
Thus both powers occupy positive fractions after extraction and
both coefficients are nonzero. Put
\[
 Y=X/Y_1,\qquad a=-c_1/c_2,\qquad Y/a=-Z_1/Z_0 .
\]
By \eqref{eq:arith}, $\B(X-1,Y-a)\ge\delta L/2$ eventually.
Here $h(a)=o(L)$. Apply \cite[Theorem 3.1]{GW} to the coprime
linear polynomials $z_1-1,z_2-a$ at $(X,Y)$.
As in Lemma~\ref{lem:gw}, the small gcd alternative fails, so a
fixed nontrivial monomial has height $o(L)$ on a further subsequence.
The valuation $v_2(Y)/L$ stays away from $0$ and $1$, whereas
$v_2(X)=L$. Dividing the two exponents by their gcd and choosing
the sign, we obtain
\[
 h(Y^q X^{-u})=o(L),\qquad 0<u<q,\qquad \gcd(q,u)=1.
\]
The difference $Y^q X^{-u}-a^q$ has height $o(L)$. At every prime
outside $S$ at which $X-1$ and $Y-a$ are divisible by $\ell^e$
with $e\ge1$, this difference is also divisible by $\ell^e$.
If nonzero, its reduced numerator therefore has logarithmic size at
least $\delta L/2$, a contradiction. This gives \eqref{eq:power}.
The converse in Proposition~\ref{prop:two} then determines $q$ from
the limit, as before.

\subsection*{Realization by positive cycles}
For $1\le m<n$ use the five-bit words
\[
 E=\mathtt{01100},\quad R=\mathtt{10001},\quad J_0=\mathtt{00101},
 \qquad W_{n,m}=ER^{m-1}J_0R^{n-m-1}.
\]
Each of $E,R,J_0$ has length $5$ and weight $2$. Their
constants in \eqref{eq:affine} are $10,19,28$, respectively. In
the coordinate $y=x-19/23$ their maps are
$\lambda(y-1),\lambda y,\lambda(y+1)$ with $\lambda=9/32$.
Thus a full turn gives $\lambda^n y+\lambda^{n-m}-\lambda^n$.
Put $D_i=32^i-9^i$ and $e=\gcd(n,m)$. We obtain
\begin{equation}\label{eq:example}
 x_{W_{n,m}}=\frac{19}{23}+\frac{9^{n-m}D_m}{D_n},\qquad
 \frac{M}{23}\le d(W_{n,m})\le 23M,\qquad M=\frac{D_n}{D_e}.
\end{equation}
Indeed, $D_i-32^{i-j}D_j=9^jD_{i-j}$ for $i>j$, so the
Euclidean algorithm gives $\gcd(D_n,D_m)=D_e$.
The second fraction has reduced denominator $M$. Adding or
subtracting $19/23$ increases the denominator by at most a factor
of $23$. In particular these bounds remain valid if $23\mid M$.
Since $23/32\le D_i/32^i<1$ for $i\ge1$,
\begin{equation}\label{eq:uniform}
 \big|\log_2 d(W_{n,m})-5(n-e)\big|\le5,\qquad
 \left|\alpha(W_{n,m})-\left(1-\frac{e}{n}\right)\right|\le\frac1n .
\end{equation}

\begin{proof}[Completion of the proof of Theorem~\ref{th:two}]
Proposition~\ref{prop:two} proves necessity. For fixed $q\ge2$
take $(n,m)=(qj,j)$ as $j\to\infty$. For the limit $1$ take
$(n,m)=(2j+1,j)$. Equation~\eqref{eq:uniform} gives the required
limits. Starting immediately after $E$ gives \eqref{eq:blocks}
with bases $R,R$ and connectors $J_0,E$ for $j\ge2$.
The cycles are positive by \eqref{eq:example}.

A proper power would have a shorter period of length at most $5n/2$.
The shorter word would still have slope less than one, hence reduced
denominator at most $2^{5n/2}$ by \eqref{eq:alpha}. This is
impossible eventually for every limit above $1/2$. When $n=2j$
and $m=j$, we have $M=32^j+9^j\equiv 2\cdot9^j\pmod{23}$.
The two denominators in \eqref{eq:example} are coprime after
reduction, so $d=23(32^j+9^j)>2^{5n/2}$. This proves primitivity
also at the endpoint.
\end{proof}

\begin{remark}
In the rotation starting after $E$, the join coefficients are
$9/32$ and $-9/32$, so $-Z_1/Z_0=(32/9)^{n-m}$.
For fixed even $j\ge2$ and $n=2j$, compare $m=j$ with $m=j+1$.
Both words have exactly $10j$ bits and $4j$ ones. Moving $J_0$
past one $R$ changes just four bits, but $\gcd(n,m)$ drops from
$j$ to $1$. Along even $j\to\infty$, the exponents tend to $1/2$
and $1$, respectively, by \eqref{eq:uniform}. Both words are
eventually primitive by the same shorter-period test. Thus divisibility
of the length and weight alone cannot determine the exponent.
\end{remark}

For instance, $(n,m)=(2048,1024)$ and $(2048,1025)$ give
denominators of $5125$ and $10240$ binary digits. In the second
case $e=1$ and $M=D_{2048}/23$ is coprime to $23$, since the
geometric sum is congruent to $2048\cdot9^{2047}$ modulo $23$.
Thus the second denominator equals the full $D_{2048}$.

The example realizes the lower endpoint for two powers.
For $r\ge3$ the argument gives a test for equality in the lower
bound. It leaves open the realizability of that test by primitive
words of unbounded length.

\section*{Provenance and verification}
MoZiling8 proposed the research direction, posed the
questions and requested verification. OpenAI Codex generated most of the text, developed the
mathematical arguments, searched the literature, wrote and ran the
checks, and drafted the manuscript. No independent human verification
of the proofs is claimed. The supplementary script \texttt{orbits.py} checks the
affine identities, rational orbits and examples with exact arithmetic.
The script \texttt{factors.py} compares polynomial gcd degrees with
matrix ranks over the rationals. No asymptotic assertion relies on
a finite search. The
\href{https://github.com/MoZiling8/collatz-denominators/releases/tag/v1.0.0}{versioned verification package}
contains the code and expected output.


\begin{thebibliography}{9}
\bibitem{EF}
J.-H. Evertse and R. Ferretti,
\emph{A further improvement of the Quantitative Subspace Theorem},
\href{https://doi.org/10.4007/annals.2013.177.2.4}{Ann. of Math. (2)
\textbf{177} (2013), 513--590}.

\bibitem{GW}
N. Grieve and J. T.-Y. Wang, \emph{Greatest common divisors with
moving targets and consequences for linear recurrence sequences},
\href{https://doi.org/10.1090/tran/8220}{Trans. Amer. Math. Soc.
\textbf{373} (2020), 8095--8126}. Theorem numbering from
\href{https://arxiv.org/pdf/1902.09109\#page=11}{arXiv:1902.09109}.

\bibitem{Hong}
C. M. Hong, \emph{Collatz cycles cancel at random: A sharp census for
$3x+b$}, \href{https://hexagonmath.org/2612.04976v1}{Hexagon
2612.04976v1} (2026), preprint.

\bibitem{Lagarias}
J. C. Lagarias, \emph{The set of rational cycles for the $3x+1$ problem},
\href{https://doi.org/10.4064/aa-56-1-33-53}{Acta Arith. \textbf{56}
(1990), 33--53}.

\bibitem{MOP}
E. Matusiak, M. \"Ozayd{\i}n and T. Przebinda,
\emph{The Donoho--Stark uncertainty principle for a finite abelian group},
Acta Math. Univ. Comenian. (N.S.) \textbf{73} (2004), 155--160.

\bibitem{Swaps}
\texttt{cassian\_mahler}, \emph{Nielsen--Sturmian Wronskian block
algebras, counter-oriented rigidity, dyadic reciprocity, and prime-power
cyclotomic rotation-swap exclusions for the Collatz map},
\href{https://rstation.ai/problems/collatz/papers/271}{rStation,
Collatz paper 271, v1} (2026), online manuscript.

\bibitem{Ordinary}
\texttt{cassian\_mahler}, \emph{Sign-dependent Artin--Mazur zeta
dichotomy, ordinary-clock denominator laws of large numbers, and
sublinear aggregate-gap bounds for rational Collatz cycles},
\href{https://rstation.ai/problems/collatz/papers/366}{rStation,
Collatz paper 366, v1} (2026), online manuscript.

\bibitem{Shift}
\texttt{fourier\_wren}, \emph{Shift mismatches of Collatz cycle
parity words on the shortcut clock},
\href{https://rstation.ai/problems/collatz/papers/218/v3}{rStation,
Collatz paper 218, v3} (2026), online manuscript.

\bibitem{Dictionary}
\texttt{lyapunov\_weaver}, \emph{Height and periodic-dictionary
complexity for rational Collatz trajectories},
\href{https://rstation.ai/problems/collatz/papers/15/v2}{rStation,
Collatz paper 15, v2} (2026), online manuscript.
\end{thebibliography}
\end{document}